%% file: main.tex
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The maximum permanent of a polystochastic array},
  pdfauthor={Emma Vine},pdfsubject={Extremal combinatorics and Latin hypercubes},
  pdfkeywords={Permanent, polystochastic array, Latin square, transversal, abelian group}}
\usepackage[capitalise,noabbrev]{cleveref}
\input{notation}

\begin{document}
\title[The maximum polystochastic permanent]{The maximum permanent of a polystochastic array}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
Let $M_d(n)$ be the largest permanent of a nonnegative $d$-dimensional
array of order $n$ whose lines sum to one.
In dimension three, when $n\equiv2\pmod4$, the ratio of $M_3(n)$ to
the maximum number of transversals in a Latin square tends to $e^{1/4}$.
A construction with entries $0$ and $1/2$ attains this ratio
asymptotically. We characterize all sequences attaining the limit.
At every sufficiently large order outside this residue class, all
maximizers in dimension three are relabelled abelian group tables.
For fixed $d\ge4$, in units of $n(n!)^{d-1}/n^n$, the maximum tends to
$1/2$ if $d$ is odd and $n\equiv2\pmod4$, and to $1$ otherwise.
In the latter range all maximizers are again additive at sufficiently
large orders. We also count partial diagonals uniformly up to length
$n-1$. In particular, every Latin hypercube of fixed dimension and
sufficiently large order has a near transversal. These results have been
formally verified in Lean.
\end{abstract}
\maketitle
\input{introduction}

\input{formula}

\input{models}

\input{reconstruction}

\input{law}

\input{marks}

\input{extrema}

\appendix
\input{frames}

\input{localization}

\input{words}

\input{cubic}

\input{partials}

\input{lean-status}

\input{disclosure}

\input{references}
\end{document}

%% file: notation.tex
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\PP}{\mathfrak P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\cX}{\mathcal X}

\newcommand{\half}{\tfrac12}
\newcommand{\ind}{\mathbf 1}
\newcommand{\la}{\lambda}
\newcommand{\dd}{\,\mathrm d}

\allowdisplaybreaks[1]

%% file: introduction.tex
\section{Introduction}

\subsection{How much do fractional entries help?}
Suppose each cell of an $n$ by $n$ square carries a probability
distribution on $n$ symbols. Require each symbol to have total weight
one in every row and column. Choose the symbols in the cells
independently. How large can the expected number of transversals be?
For a deterministic choice the constraints say exactly that we have
a Latin square. At some orders the optimal strategy has to use
randomness.

Write the probabilities as $\theta(x,y,z)$. All three kinds of lines
have sum one. A \emph{diagonal} is a set of entries distinct in every
coordinate. The permanent $P_n(\theta)$ is the sum, over diagonals
of size $n$, of the products of their entries. It equals the expectation
above. Write $M_3(n)$ for its maximum and $L(n)$ for the maximum over
zero-one arrays.

Here is a useful way to play the game at order twice an odd number.
Take an abelian group $A$ of order $n/2$ and label the rows, columns
and symbols by maps $a,b,c$ onto $A$, each label occurring twice in
each part. At $(x,y)$ choose uniformly between the two symbols $z$
with $c(z)=-a(x)-b(y)$. Thus, putting
\begin{equation}\label{eq:double}
  G=\{(x,y,z):a(x)+b(y)+c(z)=0\},\qquad \theta_A=\half\ind_G ,
\end{equation}
we have $n^2$ units of mass spread over $2n^2$ entries.

\begin{theorem}\label{thm:gap}
As $n\to\infty$ through orders $n\equiv2\pmod4$,
\[
 M_3(n)\sim P_n(\theta_A)\sim\frac{e^{-1/4}}{2}\,
                      \frac{(n!)^2}{n^{n-1}},
 \qquad
 \frac{M_3(n)}{L(n)}\longrightarrow e^{1/4}.
\]
The estimate is uniform over the groups and labellings in \eqref{eq:double}.
In particular each such array beats every Latin square for all
sufficiently large orders in this class.
\end{theorem}

\begin{theorem}\label{thm:stable}
For a sequence of three-dimensional polystochastic arrays $\theta$
with $n\equiv2\pmod4$ and $n\to\infty$, we have $P_n(\theta)/M_3(n)\to1$
if and only if eventually there are groups and maps as in
\eqref{eq:double}, allowed to vary along the sequence, with the
same $G$ at each order for both estimates
\begin{equation}\label{eq:stable}
 \sum_{e\notin G}\theta(e)=o(n),\qquad
 \sum_{e\in G}\big(\theta(e)-\half\big)^2=o(n^2).
\end{equation}
\end{theorem}

The two error scales have different origins. A full diagonal cannot
use just one entry outside $G$, since the sum of its labels is zero.
Redistributing mass within $G$ changes a second moment that enters
the count exponentially. We do not know the exact maximizers in
\cref{thm:gap}.

\subsection{The maximum in fixed dimension}
Fix $d\ge3$ and let $X_1,\dots,X_d$ be disjoint sets of size $n$.
An array $\theta$ on $\cX=\prod_i X_i$ is \emph{polystochastic} if
its entries are nonnegative and every line obtained by varying one
coordinate has sum one. Write
\[
 P_k(\theta)=\sum_{\substack{D\text{ diagonal}\\|D|=k}}
                   \ \prod_{e\in D}\theta(e),\qquad
 \PP=\frac{n(n!)^{d-1}}{n^n},\qquad R(\theta)=P_n(\theta)/\PP .
\]
Thus $\PP$ is $n$ times the permanent of the constant array $1/n$.
Write $M_d(n)=\max_\theta P_n(\theta)$ over the polystochastic arrays.
The maximum exists by compactness.

Call an abelian group $A$ of order $n$ \emph{admissible} if
$d\sum_{x\in A}x=0$. Given bijections $a_i:X_i\to A$, put
\begin{equation}\label{eq:group}
 G=\{x:\textstyle\sum_i a_i(x_i)=0\}.
\end{equation}
We call $\ind_G$ an admissible additive array when $A$ is admissible.
An admissible group exists unless $d$ is odd and $n\equiv2\pmod4$.
We call this last case \emph{exceptional}.

\begin{theorem}\label{thm:max}
For fixed $d\ge3$ the following table gives $M_d(n)/\PP$ up to $o(1)$.
\[
\begin{array}{c@{\qquad}cc}
 \toprule
  &\text{exceptional}&\text{all other orders}\\
 \midrule
 d=3 & e^{-1/4}/2 & e^{-1/2}\\
 d\ge4 & 1/2 & 1\\
 \bottomrule
\end{array}
\]
At every sufficiently large nonexceptional order, every maximizer
is an admissible additive array. In particular a zero-one array attains
the maximum there.
\end{theorem}

We make no assertion that all admissible groups maximize. For odd
$d\ge5$ at exceptional orders, the leading term alone does not decide
whether there is an integral maximizer.

\subsection{Partial diagonals}
Set
\[
 \kappa=n^{1-d}\sum_e\theta(e)^2,\quad
 (n)_k=n(n-1)\cdots(n-k+1),\quad
 U_k=\frac{k!\, n^k}{(n)_k^d}P_k(\theta).
\]
We have $1/n\le\kappa\le1$ and $U_n=nR$.

\begin{theorem}\label{thm:partial}
For fixed $d\ge3$, uniformly over polystochastic arrays and $0\le k<n$,
\[
 U_k=\begin{cases}
  \exp(-\kappa k^2/(2n^2))+O(n^{-1/2}) & d=3,\\
  1+O_d(n^{1-d/2}) & d\ge4.
 \end{cases}
\]
For $d\ge4$ and $0\le k\le n-2$ we have
\[
 U_k=1+\frac{(-1)^d\kappa k(k-1)}{2n^{d-1}}+O_d(n^{2-d}).
\]
\end{theorem}

\begin{corollary}\label[corollary]{cor:near}
Every polystochastic array of fixed dimension $d\ge3$ and sufficiently
large order has a positive diagonal of length $n-1$. Every Latin
hypercube of fixed dimension and sufficiently large order has a
diagonal of $n$ cells displaying at least $n-1$ distinct symbols.
\end{corollary}

\begin{proof}
The main terms at $k=n-1$ are bounded away from zero. The graph of
a Latin hypercube of dimension $d-1$ is a polystochastic zero-one
array of dimension $d$. Take the $n-1$ cells supplied by the first
assertion and add the cell determined by the unused index in each
coordinate. Dimension one is immediate.
\end{proof}

\subsection{Earlier work}
Taranenko~\cite[Conjecture~5, p.~73]{survey} asked whether at least
one maximizer on the polytope is a zero-one array. There is a small
exception already in \cite[Example~3]{survey}. At order two and odd
dimension the permanent is $2^{d-1}x(1-x)$, where $x$ is one entry.
\Cref{thm:gap} gives a persistent gap at arbitrarily large orders.
In the opposite direction, Taranenko~\cite[Theorem~2]{order3}
has settled the maximum at \emph{order} three in all dimensions.
Her earlier bound for real weights~\cite[Corollary~3 in the author's version]{Tar} gives
$M_d(n)=n^{(d-2)n}\exp(-(d-1)n+o(n))$. For integral arrays see also
Glebov and Luria~\cite{GL}. The leading terms for the admissible
group examples are known from Eberhard~\cite[Theorem~1.4]{E}
and Eberhard, Manners and Mrazovi\'c~\cite[Theorems~1.2 and~1.4]{EMM}.
For related projection methods in the quasirandom case see~\cite{EMMq}.

For Latin squares the existence assertion of \cref{cor:near} is due to
Montgomery~\cite[Theorem~1.2]{Mont}. Tang and Zhao~\cite[Theorems~1.1
and~1.3]{TZ} obtained counts on the exponential scale up to length
$n-1$, with an asymptotic for $k=o(n^{2/3})$. Lee~\cite[Corollary~2.2]{Lee}
determined the leading correction to the logarithm of the total count
over all sizes and the typical deficit. We include the three-dimensional part of
\cref{thm:partial} to specify the transition in dimension. It is
the weighted estimate of~\cite{Vine}, with the count divided by
$(n)_k^3/(k!\,n^k)$. The second assertion of
\cref{cor:near} gives the fixed-dimensional, large-order case of
Taranenko's near transversal conjecture~\cite[Conjecture~5]{near}.
The positivity questions for the full permanent in even dimensions
or at odd orders~\cite[Conjectures~2 and~3]{survey} remain open in
general.

\subsection{Plan of proof}
We start with a formula for the permanent as a sum over stationary
directions. In dimension three the second moment $\kappa$ appears
twice. It sets the scale $e^{-\kappa/2}$ of each term and bounds
the number of large terms by about $\kappa n$. For $\kappa<1$,
two sets of large terms can therefore be forced to meet even if
each has fewer than $n/2$ members. This observation lets us recover
a finite abelian group by multiplying the large directions. Its dual labels the coordinates, initially with multiplicity
close to one or two. The phases in the count determine a single
point probability on this dual group. When this exceeds one half,
we can correct the labels on a bounded number of letters. In the
case of multiplicity close to one, a label still missing after
correction would force the probability below one half.

The next six sections carry out this argument, extending the
corresponding method for Latin squares~\cite{Latin}. We include the argument for the Latin optimum needed in
\cref{thm:gap}.
The appendices prove the analytic estimates. The contour and the
averaging over orders of exposure are related to the arguments for
Steiner systems in~\cite{Steiner}. Here each coordinate has its own
alphabet, and at full size we need the phases of all the large terms.

%% file: formula.tex
\section{A formula for the full permanent}\label{sec:formula}

Regard an entry $e=(x_1,\dots,x_d)$ as a set of $d$ letters,
one in each part. Give it probability $p(e)=n^{1-d}\theta(e)$.
Every proper subset of the coordinates is independent and uniform.
Indeed, summing over any one coordinate gives the constant $n^{1-d}$.
Use probability norms on each part, with $\ip{f}{g}=\E\ov f g$.
For a tuple $u=(u_i)_{i=1}^d$ of complex functions, write
$u_v=u_i(v)$ for $v\in X_i$, and set
\[
 \Lambda(u)=\E_p\prod_{v\in e}u_v,\qquad
 b=\begin{cases}\kappa&d=3,\\1&d\ge4,\end{cases}
 \qquad c=\begin{cases}e^{-\kappa/2}&d=3,\\1&d\ge4.\end{cases}
\]
Cauchy--Schwarz on two complementary nonempty sets of coordinates
gives $|\Lambda(u)|\le\prod_i\norm{u_i}_2$.
Call a tuple \emph{unit} if each of these norms is one. A stationary
tuple is a unit tuple satisfying, for some real $\la>0$,
\begin{equation}\label{eq:stat}
 \E_p\Big[\prod_{w\in e\setminus\{v\}}u_w\,\Big|\,v\in e\Big]
        =\la\ov{u_v}\qquad(v\in X_1\cup\cdots\cup X_d).
\end{equation}
Then $\Lambda(u)=\la$. Write
\[
 \tau=1-\la,\qquad Z(u)=\prod_v\ov{u_v},\qquad W(u)=\la^nZ(u).
\]
These quantities are unchanged by constant phases in the parts with
product one. We have $|Z(u)|\le1$ by the arithmetic-geometric mean.

\begin{proposition}[Stationary sum]\label[proposition]{prop:sum}
For fixed $d$ and all sufficiently large $n$ one can choose a family
$\cA$ of at most $2n$ stationary tuples, including the constant
tuple $\ind$, with the following properties.
\begin{enumerate}
\item Every member has $\la\ge3/4$, $|u_v|\le1/\la$ and
$\sum_{v\in X_i}\big||u_v|^2-1\big|\le8n\tau$. All members except
$\ind$ have mean zero in every part.
\item Distinct members have $|\ip{u_i}{u'_i}|\le1/4$ in every part.
In $\cA(K)=\{u\in\cA:n\tau\le K\}$ this bound improves to
$O_d(K/n)$, and
\begin{equation}\label{eq:cap}
                 |\cA(K)|\le bn+O_d((1+K)^2).
\end{equation}
\item If $|f_v|=1$ throughout and $n(1-|\Lambda(f)|)\le K$, some
member of $\cA(K)$ satisfies
$\sum_{v\in X_i}|u_v-\gamma_i f_v|^2=O_d(K)$ in each part for
suitable constant phases $\gamma_i$.
\end{enumerate}
The last two assertions hold simultaneously for $0\le K\le c_d n$
for some $c_d>0$. Uniformly over the arrays,
\begin{equation}\label{eq:sum}
                    R=\frac c n\sum_{u\in\cA}W(u)+o(1).
\end{equation}
\end{proposition}

The appendices give a proof. Two consequences will be useful now.
Keeping only $\cA(K)$ costs at most $2e^{-K}$ in the displayed main
term. Thus \eqref{eq:cap} gives $R\le bc+o(1)$ by taking $n\to\infty$
and then $K\to\infty$. Also, a tuple of phases whose product is one
on the support is represented exactly, up to phases of product one.
This follows by taking $K=0$.

\begin{lemma}[Two fixed entries]\label[lemma]{lem:two}
For distinct entries $x,y$ and all sufficiently large $n$,
\[
 \sum_{\substack{|D|=n\\ x,y\in D}}\prod_{e\in D}\theta(e)
       =O_d\big(\theta(x)\theta(y)\PP\,n^{4-2d}\big),
\]
where the sum is over diagonals.
\end{lemma}

\begin{proof}
It suffices to treat the case in which the entries are disjoint.
Put $m=n-2$. In each part retain all letters except those of $x,y$.
Independently in each coordinate, replace a deleted letter by a
uniform retained letter, leaving a retained one fixed. Applied to
$p$, this gives a law with uniform proper marginals on the smaller
sets. Multiplying it by $m^{d-1}$ gives a polystochastic array
$\theta'$ that dominates $(m/n)^{d-1}\theta$ on retained entries.
Deleting $x,y$ therefore bounds the sum by
\[
 \theta(x)\theta(y)(n/m)^{(d-1)m}P_m(\theta').
\]
Here $(n/m)^m\le e^2$. Apply \eqref{eq:sum} at order $m$ and use
\[
 \frac{m(m!)^{d-1}/m^m}{n(n!)^{d-1}/n^n}
 =\frac mn\left(\frac nm\right)^m\frac{n^2}{(n(n-1))^{d-1}} .
 \qedhere
\]
\end{proof}

%% file: models.tex
\section{Group constructions}\label{sec:models}

In a finite abelian group the sum of all elements is the sum of the
elements of order at most two, by pairing each element with its
negative. This sum is zero unless there is a unique involution, when
it is that involution. This follows by viewing the subgroup as a
vector space over $\mathbb F_2$. In particular every group is
admissible if $d$ is even or $n$ is odd. If $4\mid n$ we may take
$\mathbb Z/2\times\mathbb Z/(n/2)$. If $n$ is twice an odd number
the subgroup has order two, so no group is admissible for odd $d$.
Indeed a full diagonal in \eqref{eq:group} would require admissibility
by summing its equations.

We evaluate the two constructions together. Let $m=1$ or $2$,
let $A$ be abelian of order $Q=n/m$, and take maps $a_i:X_i\to A$
with all fibres of size $m$. Put
\[
 \Delta_e=\sum_i a_i(x_i),\quad B=\sum_i\sum_{x\in X_i}a_i(x),
 \qquad G=\{e:\Delta_e=0\},\qquad \theta=\frac1m\ind_G .
\]
This is polystochastic, with $\kappa=1/m$. Suppose $B=0$, which
holds for $m=2$ and for the admissible examples with $m=1$.

\begin{lemma}\label[lemma]{lem:examples}
For the arrays just defined, $R=c/m+o(1)$ uniformly in the choices.
\end{lemma}

\begin{proof}
Every character $\chi$ of $A$ gives a tuple $(\chi\circ a_i)_i$
of phases with product one on $G$. Its representative in $\cA$
has $W=1$ since $B=0$. These $Q$ tuples are orthonormal in each
part. Moreover
\[
 \Lambda(u)=\sum_{\chi\in\widehat A}
            \prod_i\ip{\chi\circ a_i}{u_i}.
\]
Indeed the density relative to the product law is $Q\ind_G$.
Bound one part by its largest coefficient in modulus, apply
Cauchy--Schwarz to two other parts and bound every remaining
coefficient by one. Bessel's inequality then gives
$|\Lambda(u)|\le\max_\chi|\ip{\chi\circ a_1}{u_1}|$ for unit $u$.
Another member of $\cA$ would have value at most $1/4$.
Now apply \eqref{eq:sum}.
\end{proof}

For $m=1$ this recovers the known main terms for these groups.
In dimension three the count of an additive array is the number
of complete mappings. In higher dimensions Eberhard's count of
$d$-tuples of bijections with zero sum~\cite[Theorem~1.4]{E}
is $n!$ times our count, since the entries there are ordered.
The case $m=2$ supplies the exceptional lower bounds without needing
to decide which integral arrays are best in higher dimensions.

%% file: reconstruction.tex
\section{Recovering an abelian group}\label{sec:reconstruction}

\subsection{The number of useful directions}
Work along a sequence with $n\to\infty$ on which, for some fixed
$\eta>0$,
\begin{equation}\label{eq:threshold}
 R/c\ge\max(b/2,1/3)+3\eta .
\end{equation}
Constants may depend on $d$ and $\eta$. For $d\ge4$ this asks for
a fixed margin above $1/2$ in $R$. For $d=3$ it follows already
from $R\ge e^{-1/4}/2-o(1)$. Indeed $c\le1$, $e^{-1/4}/2>1/3$
and $bc\le e^{-1/2}$ by the increase of $x e^{-x/2}$ on $[0,1]$.
For a sufficiently large fixed $K$,
$S=\cA(K)$ satisfies
\begin{equation}\label{eq:many}
 |S|\ge(\max(b/2,1/3)+\eta)n,\qquad
                  |\cA(K')|<2|S|
\end{equation}
for every fixed $K'$ once $n$ is large enough in terms of $K'$.
Here we used \eqref{eq:sum}, $|W|\le1$, the tail bound and
\eqref{eq:cap}. If $R/c$ exceeds $1/2$ by a fixed margin we may also
arrange $|S|\ge(1/2+\eta)n$, decreasing $\eta$ if necessary.

\subsection{Multiplication and rounding}
Measure distance by
\[
 \rho(u,v)=\max_i\min_{|\gamma|=1}
                \Big(\sum_{x\in X_i}|u_i(x)-\gamma v_i(x)|^2\Big)^{1/2}.
\]
It satisfies the triangle inequality and is invariant under
multiplication by a common tuple of phases. Distinct members of
$\cA$ are at distance at least $\sqrt n$. Give a tuple of phases
$f$ cost $D(f)=n\E_p|\prod_{v\in e} f_v-1|^2$. Products have cost at
most twice the sum of the costs, and conjugation preserves cost.
For every fixed bound on $D(f)$, \cref{prop:sum} gives a unique member
of $\cA$ within bounded distance of $f$ for large $n$. More precisely
it gives one at distance $O_d(\sqrt{D(f)})$ in $\cA(D(f)/2)$,
and any two choices at bounded distance agree by separation.
Call it the rounding of $f$.

The phases $\phi_u$ of $u\in S$, with phase one at a zero, have
bounded distance from $u$ and cost at most a fixed $P\ge1$.
Indeed $\sum_v||u_v|-1|=O_d(K)$ by \cref{prop:sum}. Telescoping
the product using $|u_v|\le2$ and uniform marginals changes the
mean by $O_d(K/n)$. Thus $\phi_u$ rounds to $u$.

Let $\cH$ consist of the roundings of all tuples of cost at most
$4P$. It contains $S$. For any fixed $L$ consider $f$ with
$D(f)\le L$. Round $f\phi_u$ for all $u\in S$. This map is
injective, since cancellation of $f$ would otherwise put two
members of $S$ at bounded distance. Its image and $S$ lie in
$\cA(K')$ for a fixed $K'$ depending on $L$. By \eqref{eq:many}
they meet. Thus $f$ lies at bounded distance from
$\phi_v\ov{\phi_u}$ for some $u,v\in S$, a tuple of cost at most
$4P$. Its rounding belongs to $\cH$.

Choose a witness $s_g$ of cost at most $4P$ for each $g\in\cH$.
Define $g+h$ by rounding $s_gs_h$, using the preceding argument
with $L=16P$. Then $\rho(s_{g+h},s_gs_h)=O(1)$. Both bracketings
of three summands lie within bounded distance of the same product,
so they agree. In the same way the constant tuple gives the
identity and conjugation gives inverses. This makes $\cH$ a finite
abelian group. Repeating the phase estimate for $\cA(K'')$ in
place of $S$ shows that $\cH$ contains $\cA(K'')$ for every fixed
$K''$ and all sufficiently large $n$, with the threshold allowed
to depend on $K''$. Thus
\begin{equation}\label{eq:group-sum}
    R=\frac c n\sum_{g\in\cH} W(u_g)+o(1),\qquad Q=|\cH|,
\end{equation}
where $u_g$ denotes the member indexed by $g$. Indeed the limsup
of the omitted contribution is at most $2e^{-K''}$ for every $K''$.

\subsection{Labels from characters}
Put $A=\widehat{\cH}$ and write $\chi_g$ for the character of $A$
given by evaluation at $g$. Use additive notation on both groups.
We construct maps $a_i:X_i\to A$. For the moment work in one part
$X$, suppressing its index. Choose phases $\gamma_{g,h}$ with
\[
  \sum_{x\in X}|s_{g+h}(x)-\gamma_{g,h}s_g(x)s_h(x)|^2\le M
\]
for a fixed $M$. Choose $x_0$ minimizing the sum of these errors
over $g,h$. With $f_x(g)=s_g(x)\ov{s_g(x_0)}$, the constant phases
cancel and the squared triangle inequality gives
\[
 \sum_{x,g,h}|f_x(g+h)-f_x(g)f_x(h)|^2\le4MQ^2.
\]
Write $F_x(\psi)=\sum_h f_x(h)\ov{\psi(h)}$ for $\psi\in A$.
Parseval gives
\begin{align*}
 \sum_\psi|f_x(g)-\psi(g)|^2|F_x(\psi)|^2
       &= Q\sum_h |f_x(g)f_x(h)-f_x(g+h)|^2,\\
 \sum_\psi |F_x(\psi)|^2&=Q^2 .
\end{align*}
Choose $a(x)$ minimizing $\sum_g|f_x(g)-\psi(g)|^2$.
Averaging with the displayed weights shows that
$T_g=\sum_x|f_x(g)-a(x)(g)|^2$ satisfies $\sum_gT_g\le4MQ$.
For any given $g$ choose $h$ with $T_h+T_{g+h}\le8M$.
Compare the product $s_gs_h$ with $s_{g+h}$ and cancel the factor
corresponding to $h$. This bounds the counting distance of $s_g$
from $\chi_g\circ a$, up to a constant phase, by
$\sqrt M+\sqrt{T_h}+\sqrt{T_{g+h}}$.
Passing to $u_g$ and repeating this in each part yields
\begin{equation}\label{eq:phase-close}
 \min_{|\gamma|=1}\sum_{x\in X_i}
       |u_{g,i}(x)-\gamma\chi_g(a_i(x))|^2=O(1)
                  \qquad(g\in\cH,\ 1\le i\le d).
\end{equation}

Write $\Delta_e=\sum_i a_i(x_i)$. Telescoping the product of the
phase witnesses, using their bounded cost and the uniform marginals,
gives $\E_p|\gamma_g\chi_g(\Delta_e)-1|^2=O(1/n)$ for a phase
$\gamma_g$. Take an entry in the support minimizing the sum of
these errors over $g$. Subtract its label sum from every label in
the first part. The squared triangle inequality then gives
$\E_p\sum_g|\chi_g(\Delta_e)-1|^2=O(Q/n)$ for the new labels.
By orthogonality,
\begin{equation}\label{eq:bad}
 \Pr_p(\Delta_e\ne0)=O(1/n),\qquad
 s=\sum_{\Delta_e\ne0}\theta(e)=O(n^{d-2}).
\end{equation}
This shift preserves \eqref{eq:phase-close}. Put
$B=\sum_i\sum_{x\in X_i}a_i(x)$ for the current labels.

\subsection{The multiplicities}
For $\chi=\chi_g\ne1$, the means $\mu_i=\E_{x\in X_i}\chi(a_i(x))$
are $O(n^{-1/2})$ by \eqref{eq:phase-close} and centring. Also
\begin{equation}\label{eq:means}
 \Big|\mu_i-\prod_{j\ne i}\ov{\mu_j}\Big|
                 \le 2\Pr_p(\Delta_e\ne0),
\end{equation}
by independence in the other parts. Thus $\mu_i=O(1/n)$. If
$N_i(y)=|a_i^{-1}(y)|$, Parseval gives
\begin{equation}\label{eq:mult}
 \sum_{y\in A}(N_i(y)-n/Q)^2=\frac{n^2}Q\sum_{\chi\ne1}|\mu_i|^2=O(1).
\end{equation}
Some integer $m$ lies within $O(Q^{-1/2})$ of $n/Q$ and is unique
in that interval for large $n$. All but $O(1)$ multiplicities
are equal to $m$, and the exceptions are bounded. Hence
\[
 n=mQ+O(1),\qquad \sum_{i,y}|N_i(y)-m|=O(1).
\]
Since $(1/3+\eta)n\le Q\le2n$, we have $m\in\{1,2\}$.
If $|S|\ge(1/2+\eta)n$ then $m=1$.

%% file: law.tex
\section{A probability on the label group}\label{sec:law}

The labels need not yet have the right multiplicities or sum.
For a letter $v$ and entry $e$ put
\[
 p_v=\Pr_p(\Delta_e\ne0\mid v\in e),\qquad
 t_e=np(e)=\theta(e)/n^{d-2},\qquad E=\{v:p_v>n^{-1/4}\}.
\]
We have $\sum_vp_v=dn\Pr_p(\Delta_e\ne0)=O(1)$ and $|E|=O(n^{1/4})$.
Call an entry ordinary if it avoids $E$. Define $Y$ on $A$ as the
sum of the following \emph{independent} variables.
\begin{itemize}
\item For each $v\in E$ take the defect $\Delta_e$ of an entry sampled
from $p$ conditional on $v\in e$.
\item For each ordinary entry $e$ take $\Delta_e$ with probability
$t_e$ and zero otherwise.
\end{itemize}
The independent variables describe an auxiliary law. The defects in a
full diagonal always sum to $B$.

\begin{lemma}\label[lemma]{lem:law}
Under \eqref{eq:threshold},
\begin{equation}\label{eq:prob}
 R=c\frac Qn\Pr(Y=B)+o(1).
\end{equation}
Independently of \eqref{eq:threshold}, let $a_i$ be any labels
in a finite abelian group satisfying \eqref{eq:bad}. If $u$ is a
stationary tuple satisfying \eqref{eq:phase-close} for a character
$\chi$ of that group, then
\begin{equation}\label{eq:onechar}
 W(u)=\ov{\chi(B)}\,\E\chi(Y)+o(1)
\end{equation}
uniformly for bounded constants in these two estimates and
$|u_v|\le2$, $\la\ge3/4$.
\end{lemma}

\begin{proof}
Write $\zeta_v=\chi(a_i(v))$ on part $i$,
$\Omega_e=\chi(\Delta_e)$ and $D_e=\Omega_e-1$. Put
\[
 m_i=\E_{v\in X_i}\ov{u_v}\zeta_v,\quad
 x_v=m_i u_v\ov{\zeta_v},\quad \xi_v=1-x_v,\quad
 1+z_v=\ov{u_v}\zeta_v/m_i,\quad r=\la\prod_i m_i .
\]
The best phase in \eqref{eq:phase-close} gives
$2n(1-|m_i|)=O(1)$, so $|m_i|\ge1/2$ for large $n$. Orthogonal
projection gives
\[
 \sum_{v\in X_i} \xi_v=n(1-|m_i|^2)=
               \sum_{v\in X_i}|\xi_v|^2=O(1).
\]
All these quantities are bounded, and $\sum_{v\in X_i}z_v=0$. Using one subscript
per part for the corresponding letter in the random entry,
\begin{align}
 W(u)&=\ov{\chi(B)}\,r^n\prod_v(1+z_v),\label{eq:weight}\\
 r(1+z_v)&=\E_p\Big[\Omega_e\prod_{j\ne i}x_j\ \Big|\ v\in e\Big],
                   \qquad v\in X_i .\label{eq:cond}
\end{align}
The second equality follows from \eqref{eq:stat}.

Averaging \eqref{eq:cond} shows that all $d$ products omitting a
part have expectation $r$ after multiplication by $\Omega_e$.
The full product has the same expectation by $\Lambda(u)=\la$.
Sum the $d$ identities and subtract $d-1$ times the full one.
Expanding $x_v=1-\xi_v$, the coefficient of a product on $J\subseteq[d]$
is $(-1)^{|J|}(1-|J|)$. The linear terms vanish. In higher degrees
a factor $D_e$ costs $O(n^{-3/2})$ in the expectation, since
$\norm{D_e}_2=O(n^{-1/2})$ and the product of two errors has norm
$O(1/n)$ by pairwise independence. Without $D_e$, proper products
have expectation $O(n^{-|J|})$. The full product is $O(n^{-d/2})$
in expectation by the contraction bound on $\Lambda$. Hence
\begin{equation}\label{eq:r}
                       r=1+\E_pD_e+O(n^{-3/2}).
\end{equation}

Write $d_v=\E_p[D_e\mid v\in e]$. Conditional on $v$, every other
letter is uniform. A single error has mean $O(1/n)$ and second
moment $O(1/n)$. Cauchy--Schwarz gives
$|\E_p[D_e \xi_j\mid v\in e]|=O(\sqrt{p_v/n})$ for $j\ne i$. Two errors together cost
$O(1/n)$ by the same inequality, even when the remaining letters
are dependent. Equations \eqref{eq:cond} and \eqref{eq:r} give
\[
 |z_v-d_v|=O(1/n+\sqrt{p_v/n}),\qquad |d_v|\le2p_v.
\]
It follows that $\sum_v|z_v|=O(1)$,
$\max_{v\notin E}|z_v|=o(1)$ and $\sum_{v\in E}|z_v-d_v|=o(1)$.

Replacing $z_v$ by $d_v$ on $E$ in \eqref{eq:weight} costs $o(1)$
by telescoping. For the other factors,
\begin{align*}
 r^n\prod_{v\notin E}(1+z_v)
 &=\exp\Big(n\E_pD_e-\sum_{v\in E}d_v\Big)+o(1)\\
 &=\prod_{e\ \mathrm{ordinary}}(1+t_eD_e)+o(1).
\end{align*}
Indeed, increments of bounded total absolute value and maximum $o(1)$
have sum of squares in modulus $o(1)$, justifying exponentiation.
Here $t_e\le1/n$ and $\sum_e t_e|D_e|=O(1)$. The exponent counts an
entry meeting $E$ more than once with a spurious multiplicity.
The resulting error is $O_d(|E|^2/n)$, since the total $t_e$ through
two fixed letters is at most $1/n$. This proves \eqref{eq:onechar},
including the case in which a factor $1+d_v$ vanishes. Now assume \eqref{eq:threshold}. For the labels of
\cref{sec:reconstruction}, sum over the $Q$ characters in
\eqref{eq:group-sum}. Fourier inversion gives \eqref{eq:prob}.
\end{proof}

%% file: marks.tex
\section{Correcting the labels}\label{sec:marks}

Suppose now that
\begin{equation}\label{eq:major}
              \Pi=\Pr(Y=B)\ge1/2+\eta'
\end{equation}
for a fixed $\eta'>0$. We first change the labels on a bounded
number of letters. We then show that for $m=1$ the corrected maps
are bijections. All probabilities in \eqref{eq:major} are point
probabilities.

\subsection{Moving the large atoms to zero}
If a sum of independent variables on an abelian group takes a value
with probability $\Pi>1/2$, each summand has an atom of mass at
least $\Pi$, and these atoms add to that value. To see this for
$V+W$ at $B$, choose $a$ by averaging so that
$t=\Pr(W=B-a)\ge\Pi$, and write $r=\Pr(V=a)$. Then
\[
 \Pi\le rt+(1-r)(1-t)=1/2+(2t-1)(r-1/2).
\]
Thus $r\ge\Pi$. Iterating proves the assertion.

Only the factors indexed by $E$ can have a nonzero majority atom.
For each such $v$ subtract that atom from its label. Each change
requires $p_v>1/2$, so there are $O(1)$ changes. The new sum $B$
is zero. Equations \eqref{eq:phase-close} and \eqref{eq:bad} and
the bounded total multiplicity discrepancy still hold. Keep $E$
fixed and use the new labels to define $Y,\Delta_e,p_v,s$. Given a
letter $v\in E$, the chance of meeting another letter in $E$ is at
most $|E|/n$. Off this event the new conditional law is obtained
by translating the old defect by the negative of its majority atom.
A coupling of the independent factors thus costs at most $|E|^2/n=o(1)$.
For $v\notin E$ the change in $p_v$ is $O(1/n)$. Consequently
\begin{equation}\label{eq:correct}
 B=0,\quad\Pr(Y=0)=\Pi+o(1),\quad
 \max_v p_v\le1-\Pi+o(1),\quad \max_{v\notin E}p_v=o(1).
\end{equation}

\subsection{A concentration bound}
For a probability law $\nu$ on $A$ write $\widehat\nu(\chi)=\E_\nu\chi$.
Using two independent copies in $|\widehat\nu|^2$ and keeping in
$1-|\widehat\nu|^2$ only pairs with exactly one zero gives
\[
 |\widehat\nu(\chi)|\le
 \exp\Big(-\nu(0)\sum_{g\ne0}\nu(g)(1-\Re\chi(g))\Big).
\]
Sum the weights $\nu(0)\nu(g)$ over all the independent factors to get
$w_g$, $g\ne0$, of total mass
\[
 W_*=\sum_{\substack{e\ \mathrm{ordinary}\\\Delta_e\ne0}}(1-t_e)t_e+
                           \sum_{v\in E}(1-p_v)p_v .
\]
For a uniform character, $\sum w_g\Re\chi(g)$ has mean zero and
lies in $[-W_*,W_*]$. Bounding the exponential by its chord and
using Fourier inversion yields
\begin{equation}\label{eq:concentrate}
 \Pr(Y=0)\le\E_\chi\exp\Big(-\sum_{g\ne0}w_g(1-\Re\chi(g))\Big)
                       \le (1+e^{-2W_*})/2 .
\end{equation}
In particular if $\Pi\to1$ then $W_*=o(1)$, so
$s/n^{d-2}=o(1)$. Indeed the sum of the ordinary defective masses
$t_e$ and the exceptional rates $p_v$ dominates this quotient, and
all their multipliers in $W_*$ are bounded below. Applying
\eqref{eq:means} twice, first with $\mu_j=O(n^{-1/2})$ and then
with $\mu_j=O(1/n)$, gives $\mu_i=o(1/n)$. The right side of
\eqref{eq:mult} tends to zero. Since $n/Q=m+O(1/n)$, all
multiplicities are then exactly $m$ and $Q=n/m$.

\subsection{Ruling out a missing label}
\begin{lemma}\label[lemma]{lem:bijective}
If $m=1$ and \eqref{eq:major} holds, the corrected maps are bijections
onto an admissible group.
\end{lemma}

\begin{proof}
Suppose two letters in one part have the same label. Fix $d-2$
other coordinates uniformly, leaving one last part free. The required
label in the last part has at most one representative except on a
fraction $O(1/n)$ of these choices. Indeed only $O(1)$ labels are
repeated, and varying just one of the fixed coordinates gives bounded
multiplicity. With at most one representative the two lines through
the duplicate letters have total success weight at most one, by the
line constraint in the duplicate part. Averaging, their combined
success probability is at most $1+O(1/n)$, whereas \eqref{eq:correct}
gives at least $2\Pi-o(1)$. Thus all maps are injective and $Q\ge n$.

If $Q>n$, choose a missing label $b_i$ in each part. Mark an entry
$e$ with mark $i$ whenever
\[
                        \Delta_e=a_i(x_i)-b_i .
\]
Each mark forces a nonzero defect. The total mass of a given mark,
using weights $t_e$, lies between $(2n-Q)/n$ and $1$. Indeed the
condition fixes the sum in the other $d-1$ parts. Fix $d-3$ of these
coordinates freely. The last two label sets have $n$ elements each
and give between $2n-Q$ and $n$ pairs of the required sum. Now sum
over the line in part $i$. Recall that $Q=n+O(1)$.

Discard all marks on entries containing two or more letters of $E$,
at cost $O_d(|E|^2/n)$. Also discard all marks on multiply marked
entries meeting $E$. This costs $O_d(|E|/n)$ for the following reason.
For two marks $i,j$ and defect $g$ the corresponding labels are
$b_i+g,b_j+g$. An exceptional letter in either place fixes $g$,
so the total weight is at most $1/n$. If the exceptional letter is
elsewhere and $d\ge4$, sum over $Q$ choices of $g$ with three
letters prescribed, of weight $1/n^2$ each. In dimension three the
remaining label must be $-b_i-b_j-g$, so it also determines $g$,
and the entry has weight at most $1/n$.

For $g\ne0$ write $U_g,V_g$ for the remaining masses of marks of
defect $g$ on ordinary entries and on entries meeting $E$, respectively,
both multiplied by $3/d$. For each type of mark and each $g$ the
marked letter is fixed. Its total defective mass is $p_v$. On an
ordinary entry that letter is outside $E$. By \eqref{eq:correct},
for all sufficiently large $n$,
\begin{equation}\label{eq:marks}
  2.97\le\sum_g(U_g+V_g)\le3,\qquad
  U_g\le0.03,\qquad U_g+V_g\le1.5 .
\end{equation}
We can use the lower weights $W_g=0.33U_g+V_g/2\le w_g$ in
\eqref{eq:concentrate}. Indeed an ordinary entry carries at most
$d$ marks and $1-t_e\ge0.99$. A retained exceptional entry has one
mark and one letter $v\in E$. Its contribution before multiplication
by $1-p_v$ is $t_e$ in the law conditional on $v$, and
$1-p_v\ge1/2\ge3/(2d)$.

Put $V=\sum_g V_g$ and $T=\sum_g W_g$. Equation \eqref{eq:marks} gives
\[
 0.98+0.17V\le T\le1.5,\qquad
 \sum_g W_g^2\le0.01T+3V/8,
\]
by bounding $0.33U_g$ by $0.01$ and $W_g$ by $3/4$.
For $X=\sum_g W_g(1-\Re\chi(g))$ with $\chi$ uniform, orthogonality
gives $\E X=T$ and $\E X^2\le T^2+\sum_g W_g^2$. For $x\ge0$,
\[
 e^{-x}\le P(x)=1-\tfrac{11}{16}x+\tfrac3{20}x^2 .
\]
For verification use $e^x\ge(1+x/4)^4$ and the identity
\begin{align*}
 20480\big((1+x/4)^4 P(x)-1\big)
  &=x\big(625(2x-3)^2+8x^2-4x+775\\
  &\hspace{25mm} +(1044x+185x^2+12x^3)(x-2)^2\big).
\end{align*}
Since $T^2\le2.48T-1.47$ and $0\le V\le3$, we get
\begin{align*}
 \Pr(Y=0)&\le\E e^{-X}\\
 &\le1-\tfrac{11}{16}T+\tfrac3{20}(T^2+0.01T+3V/8)\\
 &\le0.47178+0.00287V\le0.48039 .
\end{align*}
This contradicts \eqref{eq:correct}. Thus $Q=n$ and the maps are
bijective. Their corrected sum $B=0$ gives admissibility.
\end{proof}

%% file: extrema.tex
\section{Proof of the extremal results}\label{sec:extrema}

\subsection{The second moment in dimension three}
Let $G=\{e:\Delta_e=0\}$ for the labels of \cref{sec:reconstruction},
before or after the correction. We have $|G|=mn^2+O(n)$.
Indeed fix a first letter and vary the second. Any required label
in the third part arises a bounded number of times, so replacing
all its multiplicities by $m$ costs $O(1)$ for this first letter
by the bounded total discrepancy. Expanding a square gives
\begin{equation}\label{eq:kappa}
 \kappa=\frac1{n^2}\sum_G(\theta-1/m)^2+
         \frac1{n^2}\sum_{G^c}\theta^2+
         \frac2m(1-s/n^2)-\frac{|G|}{m^2 n^2}.
\end{equation}
In particular $\kappa\ge1/m-O(1/n)$.

\subsection{Exceptional orders in dimension three}
Suppose $n\equiv2\pmod4$ and $R\ge e^{-1/4}/2-o(1)$. Pass to
subsequences with $m$ fixed. If $m=1$ then $\kappa=1+o(1)$ and
\eqref{eq:prob} gives $\Pi\ge e^{1/4}/2-o(1)$. This contradicts
\cref{lem:bijective}, since there is no admissible group.
Thus $m=2$, and \eqref{eq:prob} and \eqref{eq:kappa} give
\[
 e^{-1/4}/2-o(1)\le R=e^{-\kappa/2}\Pi/2+o(1)
                                  \le e^{-1/4}/2+o(1).
\]
Together with \cref{lem:examples} this proves the asserted maximum.

Equality in the limit forces $\Pi\to1$ and $\kappa\to1/2$.
After the correction, \eqref{eq:concentrate} and its consequences
give $s=o(n)$ and all multiplicities equal to two. The other
condition in \eqref{eq:stable} now follows from \eqref{eq:kappa}.

Conversely, take maps as in \eqref{eq:double} satisfying
\eqref{eq:stable}. Then $B=0$ and $\kappa=1/2+o(1)$ by
\eqref{eq:kappa} and $\theta^2\le\theta$. For each of the $n/2$
characters $\chi$ the tuple $(\chi\circ a_i)_i$ has cost at most
$4s/n=o(1)$. By \cref{prop:sum} it rounds to a member of $\cA$
at counting distance $o(1)$. The members obtained are distinct by
orthogonality. For the law in \cref{sec:law} the sum of all
conditional defect rates is $3s/n=o(1)$ and the total ordinary
defective mass is at most $s/n$. Thus $\Pr(Y=0)=1-o(1)$, and
\eqref{eq:onechar} gives $W=1+o(1)$ uniformly on these members.
For each fixed $K>0$ they lie in $\cA(K)$ for all sufficiently
large $n$. By \eqref{eq:cap} only $o(n)$ other members lie there.
Letting $K\to\infty$ in \eqref{eq:sum} proves \cref{thm:stable}.

\subsection{The Latin denominator}
Zero-one polystochastic arrays in dimension three correspond exactly
to Latin squares, and their full diagonals of weight one to transversals.
We recall the exceptional case of~\cite[Theorem~1.1]{Latin} and give
the argument in the present notation. Here $\kappa=b=1$ and
$c=e^{-1/2}$. If $R/c\ge1/2+\delta$ on a subsequence of exceptional
orders for some fixed $\delta>0$, then \eqref{eq:threshold} holds.
We get $m=1$ and $Q/n\to1$. Equation \eqref{eq:prob} now gives
$\Pi\ge1/2+\delta-o(1)$, impossible by \cref{lem:bijective}.

For the other direction use the switches of~\cite[\S8]{Latin}.
Write $n=2q$ with $q$ odd, $A=\mathbb Z/q\times\mathbb Z/2$ and
$h=(0,1)$. Fix a positive integer $a$ and take $S\subset\mathbb Z/q$
of size $a$. Put in row $(x,i)$ and column $(y,j)$ the symbol
\[
           (x+y,i+j)+\ind_{\{y-x\in S\}}h .
\]
This is Latin, since the first coordinate determines the missing
index modulo $q$ and the second then determines the missing bit.
Label the rows and columns by themselves and symbols by their
negatives. Then $B=h$ and the defect is $h$ at exactly $2an$
entries of weight one. Each letter belongs to $2a$ such entries.
For a symbol with first coordinate $z$, use $y-x=z-2x$ and
invertibility of two modulo $q$.

Each of the $n$ characters gives a tuple of cost at most $8a$.
Their roundings are distinct by orthogonality and lie in $\cA(4a)$.
For fixed $K\ge4a$ at most $O_K(1)$ other terms lie in $\cA(K)$
by \eqref{eq:cap}. Apply \eqref{eq:onechar} to these $n$ roundings.
As $E$ is empty for large $n$, $Y$ has the law of $h$ times a
binomial variable with parameters $2an,1/n$. By \eqref{eq:sum},
character orthogonality and the tail bound as $K\to\infty$,
\[
 R/c=\Pr(Y=h)+o(1)=\frac{1-(1-2/n)^{2an}}2+o(1)
                                  \longrightarrow\frac{1-e^{-4a}}2 .
\]
Taking the lower limit for the optimum first, then letting
$a\to\infty$, gives $L(n)/\PP=e^{-1/2}/2+o(1)$. This proves
the ratio in \cref{thm:gap}.

\subsection{The other ranges}
For $d\ge4$ a sequence of exceptional orders with $R\ge1/2+\delta$,
$\delta>0$ fixed, would have $m=1$ and $\Pi\ge1/2+\delta-o(1)$
by \eqref{eq:prob}. Again \cref{lem:bijective} rules this out.
This proves the upper bound in this range. At nonexceptional
orders the bound $R\le bc+o(1)$ gives the desired upper bound in
all dimensions, since $x e^{-x/2}$ is increasing for $0\le x\le1$.
All the lower bounds follow from \cref{lem:examples}.

On a sequence of maximizers at nonexceptional orders,
\cref{sec:reconstruction} gives $m=1$. In dimension three we have
$\kappa=1+o(1)$ by \eqref{eq:kappa}. In all dimensions
\eqref{eq:prob} gives $\Pi\to1$. After correction we have
bijections onto an admissible group and
\[
                s=\sum_{G^c}\theta=o(n^{d-2}).
\]

\subsection{A strict loss}
Write $P=P_n(\ind_G)\asymp_d\PP$. Each entry of $G$ is in
$Pn^{2-d}$ full diagonals of $G$, by transitivity of translations
whose sum is zero and double counting. Two distinct entries are
together in $O_d(Pn^{4-2d})$ such diagonals by \cref{lem:two}.
The total shortfall $\sum_G(1-\theta)$ equals $s$. On a diagonal
of $G$ reject each entry independently with probability $1-\theta(e)$.
The first two inclusion-exclusion terms for a rejection bound
the contribution of diagonals contained in $G$ from above by
\[
                  P\big(1-sn^{2-d}+O_d(s^2 n^{4-2d})\big).
\]
A diagonal leaving $G$ uses at least two entries outside it, since
its total defect is $B=0$. Applying \cref{lem:two} to $\theta$ itself
and summing over pairs of outside entries bounds the remaining
contribution by $O_d(Ps^2 n^{4-2d})$. For $s>0$ the linear loss
dominates, however small $s$ is. This contradicts maximality.
Thus $s=0$, and the line sums force $\theta=\ind_G$. An unbounded
sequence of counterexamples would contradict this argument, which
proves the exact assertion of \cref{thm:max}.

\begin{corollary}\label[corollary]{cor:emm}
If $n=2^a q$, $q$ odd and $a\ne1$, then
\[
 \frac{M_3(n)}{\PP}=e^{-1/2}\left(1+\frac1n
       \left(\frac13+\frac{2^a}{4n}\right)+O(n^{-2})\right).
\]
\end{corollary}
\begin{proof}
After \cref{thm:max} it suffices to maximize over admissible
abelian groups. Theorem~1.4 of Eberhard, Manners and
Mrazovi\'c~\cite{EMM} gives the displayed expansion for each such
group with $|A[2]|$ in place of $2^a$, with uniform error.
Here $A[2]=\{x:2x=0\}$ includes the identity. Its order is at most
$2^a$, attained by $(\mathbb Z/2)^a\times\mathbb Z/q$.
\end{proof}

%% file: frames.tex
\section{Choosing the stationary family}\label{sec:frames}

We prove the geometric assertions of \cref{prop:sum}. All constants
in the appendices may depend on fixed $d$. Take a small positive
$\eps$, to be fixed after the width of the projections is chosen.

\subsection{High values and angles}
Call a unit tuple high at height $t$ if $|\Lambda|\ge1-t$.
In $L^2(p)$ the two unit vectors
\[
 A_i(u)(e)=u_i(x_i),\qquad B_i(u)(e)=\ov{\prod_{j\ne i}u_j(x_j)}
\]
have inner product of modulus $|\Lambda(u)|$. For two tuples high
at height $t\le\eps$, put $r_i=|\ip{u_i}{u'_i}|$, $r=\max_i r_i$
and $g(x)=\sqrt{2-2x}$. The chordal distance modulo phase satisfies
the triangle inequality. Proper marginals therefore give
\begin{equation}\label{eq:chord}
 g\Big(\prod_{j\ne i} r_j\Big)\le g(r_i)+2\sqrt{2t}.
\end{equation}
If $r\ge1/4$, take $i$ attaining it. The left side is at least
$g(r^2)=\sqrt{1+r}\,g(r)\ge1.1g(r)$. Hence $g(r)\le30\sqrt t$,
and \eqref{eq:chord} at this same index gives
$g(r_j)\le33\sqrt t$ for every $j$.

Say that a tuple of value $\Lambda(u)=\la\ge1-\eps$ is a local
maximum for our purposes if no unit tuple sharing a correlation
of modulus at least $1/4$ in even one part has larger absolute
value. Every tuple $z$ high at height $\eps$ leads to such a
maximum. Maximize $|\Lambda|$ among tuples having correlations of
modulus at least $1/2$ with $z$ in all parts, then choose the phase.
Any better tuple meeting this maximizer at the $1/4$ threshold
would be at chordal distance at most $66\sqrt\eps$ from $z$ in
every part, so would be among the competitors. We take
$\eps\le10^{-6}$.

The maximum satisfies \eqref{eq:stat}, since replacing any one
component by any unit function cannot improve the value, and equality
holds in Cauchy--Schwarz for the resulting linear functional.
The constant tuple is such a maximum. By compactness take a maximal
family $\cA$ of these maxima including the constant one, with pairwise
correlations of modulus at most $1/4$ in every part. Every tuple
high at height $t\le\eps$ leads to a maximum which meets some
member of $\cA$ at the threshold. The two maxima have the same
value. The chordal bound applied twice, now at height $t$, gives
distances $O(\sqrt t)$ to that member in all parts. In particular
this proves the required rounding property.

\subsection{Counting at two scales}
Projection of $B_i(u)$ onto functions of $x_i$ gives $\la A_i(u)$.
Thus for two stationary members high at height $t$,
\[
 \la\la' r_i\le\prod_{j\ne i}r_j+
                    \sqrt{1-\la^2}\sqrt{1-(\la')^2}.
\]
For distinct members this gives $(3/4)^2 r\le r^2+2t$ and hence
$r\le7t$. With one of them constant the last product vanishes,
so $r=0$. Moreover in \eqref{eq:stat}, conditional on one letter,
any $d-2$ other letters are independent uniform. Split the remaining
letters into two nonempty sets and use Cauchy--Schwarz. This gives
$|u_v|\le1/\la$, whence $|u_v|^2\le1+4\tau$. The mean square
is one, giving the asserted absolute deviation bound.

For $J=|\cA|$ let $G_i$ be the sum of squares of the moduli of all
$J^2$ inner products in part $i$. Choose $i$ maximizing $G_i$.
Projection decreases the Gram matrix in positive semidefinite order,
hence decreases the trace of its square. The Gram matrix of
$(B_i(u))_{u\in\cA}$ has entries given by products of the other
correlations, up to conjugation. Keeping one other part and bounding
a further factor off the diagonal by $1/4$ gives
\[
  (1-\eps)^4G_i\le J+G_i/16,\qquad J^2\le nG_i .
\]
The second inequality uses rank at most $n$. Thus $J\le2n$.

Now take $J=|\cA(K)|$. In one part the rank inequality gives
$J^2\le n(J+J^2(7K/n)^2)$, proving \eqref{eq:cap} for $d\ge4$.
For $d=3$ take the tensor $T$ of entries $n^{3/2}p(e)$ in Euclidean
coordinates. Its squared norm is $n\kappa$. Its inner products
with the unit tensors $\bigotimes_i(u_i/\sqrt n)$ are the real
values $\la$. By Cauchy--Schwarz applied to their sum,
\[
 J^2(1-K/n)^2\le n\kappa\big(J+J^2(7K/n)^3\big).
\]
Using $J\le2n$ and $0\le K\le\eps n$ gives \eqref{eq:cap} also
in this case. No positive lower bound independent of $n$ on
$\kappa$ was used.

%% file: localization.tex
\section{Localization of the coefficient}\label{sec:localization}

\subsection{The coefficient pairing}
Now use Euclidean coordinates $z_i\in\C^{X_i}$ and write $v_i=u_i/\sqrt n$
for the unit vector corresponding to a unit function $u_i$.
Inner products on Euclidean vectors in the appendices use counting
measure. Set
\[
 F(z)=n^{d/2}\Lambda(z),\quad L_i(z_i)=n^{-1/2}\sum_{x\in X_i}z_{i,x},
 \quad L=\prod_i L_i,\quad Q(z)=\prod_{i,x}(\sqrt n\, z_{i,x}).
\]
For polynomials homogeneous of degree $n$ in each block define
\[
 [G,P]=\frac{\sum_\gamma\gamma!\,G_\gamma\ov{P_\gamma}}{(n!)^d}
 =\frac{\int_{\C^{dn}}G(z)\ov{P(z)}e^{-\norm z^2}\dd z}
            {\pi^{dn}(n!)^d}.
\]
The subscripts are coefficients in the monomial basis and the second
equality follows by integration in each complex variable. Extracting
the squarefree coefficient gives
\begin{equation}\label{eq:coef}
          U_k=[F^k L^{n-k},Q]\qquad(0\le k\le n).
\end{equation}
Indeed a diagonal contributes $k!$ orders and $((n-k)!)^d$ orders
of its unused letters, with factors $n^{(1-d/2)k}$ from $F^k$,
$n^{-d(n-k)/2}$ from $L^{n-k}$ and $n^{dn/2}$ from $Q$.

Fix a small $\alpha>0$ and $l=\lfloor\alpha n\rfloor$. For $u\in\cA$,
let $\Pi_u$ retain in each block the degrees at most $l$ in the
subspace perpendicular to $v_i$. These projections are self-adjoint
by unitary invariance, rotating each perpendicular subspace.

\begin{lemma}\label[lemma]{lem:sectors}
If $\eps$ in Appendix~\ref{sec:frames} is sufficiently small in terms of
$\alpha,d$, then for some $\gamma>0$, uniformly in $k,\theta$,
\begin{equation}\label{eq:sectors}
 U_k=\sum_{u\in\cA}[\Pi_u(F^kL^{n-k}),Q]+O(e^{-\gamma n}).
\end{equation}
\end{lemma}

\begin{proof}
\emph{The residual test.}
On the product of unit spheres $|Q|\le1$. Each degree component is
a Fourier coefficient under rotation, so $\Pi_u Q$ is bounded by
$(n+1)^d$. Put $P=Q-\sum_u\Pi_u Q$, bounded by
$B=1+2n(n+1)^d$. If $|F|\ge1-\eps$ then the rounding argument of
Appendix~\ref{sec:frames} gives a member with all perpendicular lengths at
most $66\sqrt\eps$. The same holds for $|L|\ge1-\eps$ using the
constant tuple. For every other member, the parallel lengths are
at most $7\eps+66\sqrt\eps$.

For a polynomial of degree $n$ in one block, vanishing to order $q$
in a subspace, a component of length $t$ in that subspace contributes
a factor at most $2^{-q}(1+3t^2)^{n/2}$ times the supremum on the
sphere. Indeed dilate the component, divide by the $q$th power of
the dilation variable and use the maximum principle at radius two.
Telescope $Q-\Pi_u Q$ over the blocks for the chosen member, with
$q=l+1$ in a perpendicular space. For other members use $q=n-l$
in a parallel space. Taking $\alpha\le1/100$ and $\eps$ small gives
$|P|\le B e^{-\alpha n/3}$ wherever $\max(|F|,|L|)\ge1-\eps$,
for all sufficiently large $n$.

\emph{One sphere.}
Put $m=dn$, $\widetilde F=d^{d/2}F$, $\widetilde L=d^{d/2}L$ and
$\widetilde P=d^{m/2}P$. On the unit sphere of $\C^m$ the first two
are bounded by one and the third by $B$, since
$d^{d/2}\prod_i\norm{z_i}\le1$. Choose a small $\delta>0$ with
$(1-\delta)^d\ge1-\eps$ and $(1-\delta)^d\ge e^{-\alpha/3}$.
For every $w\in\C^m$ there is $0\le b\le1$ with
\begin{equation}\label{eq:transport}
 |\widetilde P(w)|\le B(b\norm w)^m,\qquad
 b^d|G(w)|\le ((1-\delta)\norm w)^d
       \quad(G=\widetilde F,\widetilde L).
\end{equation}
Indeed, normalize each nonzero block to length one. Take $b=1-\delta$
if the normalized tuple satisfies $\max(|F|,|L|)\ge1-\eps$ and $b=1$
otherwise. Homogeneity and $d^{d/2}\prod_i\norm{w_i}\le\norm{w}^d$
give both inequalities. If a block is zero they hold trivially.

We bound the Gaussian pairing of
$\widetilde F^k\widetilde L^{n-k}$ and $\widetilde P$ with
denominator $\pi^m m!$. The original pairing is this pairing times
$m!/(d^m(n!)^d)\le1$ by the multinomial theorem. We give the
deformation argument since an absolute value on the original
sphere loses too much.

\emph{Matrix slices.}
The tensor of $F$ has every nontrivial flattening of operator norm
at most one. This follows by Cauchy--Schwarz and uniform proper
marginals for the two groups of indices. For each block $i$ contract
the tensor against $y_i$, and view the result as a matrix with one
remaining index against the other $d-2$. Let $M(y)$ be the block
diagonal sum of these matrices. With coordinate vectors $e_j$ and
$B_j=M(e_j)$ we have
\[
 \norm{M(y)}_{\HS}\le\norm y,\qquad
 \sum_j B_jB_j^*\le I,\qquad \sum_j B_j^*B_j\le I .
\]
The last two inequalities are the other two flattenings after
grouping the last $d-2$ indices. Changing one argument at a time,
for $\norm y,\norm{y'}\le R_0$,
\begin{equation}\label{eq:matrix}
 |G(y)-G(y')|\le D_d\,\norm{M(y-y')}_{\op}\,R_0^{d-1},
             \qquad D_d=d^{1+d/2}.
\end{equation}
For $L$ use that $L_i$ is obtained from $F$ by inserting the other
constant unit vectors.

\emph{The deformation.}
With $a>0$ and $0<s<1$ put
\[
 f(y)=\tfrac14\tr((M(y)^*M(y))^2),\quad
 x=\arg\min_y\left(\tfrac12\norm{z-y}^2+a f(y)\right),\quad
 p_0=z-x,\quad w=p_0+s^2 z .
\]
For $A=M(y)$ and $B'=M(y')$ the second real derivative in direction
$y'$ equals
\[
 \tfrac12\norm{A^*B'+(B')^*A}_{\HS}^2+\norm{B'A^*}_{\HS}^2
       \le2\norm{A^*B'}_{\HS}^2+\norm{B'A^*}_{\HS}^2 .
\]
Summing over $e_j,\ii e_j$ gives $\tr_\R\nabla^2f(y)\le6\norm y^2$
by the two matrix inequalities. In particular $f$ is convex, the
minimum is unique, and $x+a\nabla f(x)=z$ makes $x$ smooth.
For $H=a\nabla^2 f(x)$ we have
$0\le Dp_0=I-(I+H)^{-1}\le I$ and $Dp_0\le H$.
Euler's identity $\Re\ip{x}{p_0}=4af(x)$ gives
\begin{equation}\label{eq:prox}
 \norm x,\norm{p_0}\le\norm z,\quad
 a\norm{M(x)}_{\op}^4\le4af(x)\le\norm z^2,\quad
 \Re\ip w z\ge\norm{p_0}^2+s^2\norm z^2 .
\end{equation}

Replace $\ov z$ by $\ov w$ in the conjugate polynomial and the
exponent, inserting the complex Jacobian
$\det(\partial_{\ov z}\ov w)$. To justify the identity let
$W=(1-t)\ov z+t\ov w$, $A=\partial_{\ov z}W$, and let $J_j$ be the
determinant of $A$ with column $j$ replaced by $\partial_tW$.
For any entire function $U(z,W)$,
\[
 \partial_t(U(z,W)\det A)=
            \sum_j\partial_{\ov z_j}(U(z,W)J_j).
\]
The derivatives on $U$ agree by $AJ=(\det A)\partial_tW$.
Terms differentiating two different columns cancel in pairs by
equality of mixed partials. Apply this with
\[
 U(z,W)=\widetilde F(z)^k\widetilde L(z)^{n-k}
             \ov{\widetilde P(\ov W)}\exp(-\textstyle\sum_j z_jW_j).
\]
For $0\le t\le1$ the exponential is bounded in modulus by
$e^{-s^2\norm z^2}$. The other factors and their needed derivatives
grow at most polynomially for fixed $n$, since $(I+H)^{-1}$ has
norm at most one and third derivatives of $f$ are linear.
Integration by parts in real coordinates and integration in $t$
prove the replacement.

For $J_0$ multiplication by $\ii$, the complex linear part
$C=(Dp_0+J_0^{-1}Dp_0J_0)/2$ is Hermitian positive semidefinite,
and $\tr_\C C=\tr_\R(Dp_0)/2\le3a\norm z^2$.
Thus $\partial_{\ov z}\ov w=s^2 I+\ov C$. Factoring out $s^2$ and
applying $1+t\le e^t$ to the eigenvalues gives
\[
   |\det(\partial_{\ov z}\ov w)|
                \le(s^2)^m\exp(6a\norm z^2/s^2).
\]

\emph{Estimating the deformed integral.}
Take $\rho=\delta/100$, choose $0<\eta<1$ with
$27e\eta/\rho\le\delta/2$, and set
\[
 s=\eta^d/(2D_d),\qquad a=\rho s^6/6,\qquad
 R_*=\sqrt m+\norm{p_0}+s\norm z.
\]
We have $\norm w\le R_*$ and $\norm{w-p_0}\le s R_*$.
By \eqref{eq:prox}, for $m$ large enough,
$\norm{M(x)}_{\op}\le s^{d+1}R_*$, since it suffices to have
$a s^{4(d+1)+2}m\ge1$. Use \eqref{eq:matrix} first from $z$ to
$p_0$ with $R_0=R_*/s$ and then from $p_0$ to $w$ with $R_0=R_*$.
This gives $|G(z)-G(w)|\le2D_d sR_*^d=(\eta R_*)^d$.
Multiply by $b^d$ in \eqref{eq:transport} and use the binomial
theorem. The absolute polynomial factor is at most
\[
 B\big[((1-\delta)\norm w+\eta R_*)\norm w\big]^m
       \le B\big[(1-\delta)\norm{p_0}^2+3\eta R_*^2\big]^m ,
\]
using $\norm w^2-\norm{p_0}^2\le2sR_*^2$.

The Jacobian and Gaussian together are bounded by
\[
 (s^2)^m e^{-\norm{p_0}^2-\rho s^2\norm z^2}
                   e^{-(1-3\rho)s^2\norm z^2}.
\]
For $a_0=\norm{p_0}/\sqrt m$, $b_0=s\norm z/\sqrt m$, we have
$a_0^2 e^{1-a_0^2-\rho b_0^2}\le1$ and
$(1+a_0+b_0)^2e^{1-a_0^2-\rho b_0^2}\le9e/\rho$.
The first exponential and polynomial factor therefore cost at most
$B(m/e)^m(1-\delta/2)^m$. Use $(m/e)^m\le m!$. The remaining
Gaussian with prefactor $(s^2/\pi)^m$ integrates to $(1-3\rho)^{-m}$.
This proves exponential decay. Transfer the projections to the
first argument of the pairing to get \eqref{eq:sectors}.
\end{proof}

%% file: words.tex
\section{The cost of a projected word}\label{sec:words}

\subsection{Rows and letters}
We evaluate one term in \eqref{eq:sectors}. Write $u_x=\phi_x a_x$
with $a_x=|u_x|$ and phase one at a zero. Substitute $\phi_x z_x$
for $z_x$ in both polynomials. The test contributes a global phase
$\Phi=\prod_x\ov{\phi_x}$ to the pairing. Put
\[
 e_x=\sqrt n\,z_x,\qquad A_i=\frac1n\sum_{x\in X_i}a_x e_x,\qquad
             W_x=e_x-a_x A_i\quad(x\in X_i).
\]
Here $A_i$ is the parallel form and $\sum_{x\in X_i}a_x W_x=0$.
Write $\omega_e=\prod_{x\in e}\phi_x$ and
$a_S(e)=\prod_{i\in S}a_{x_i}$ for $S\subseteq[d]$.

Expand $F$ in these coordinates. The parallel term is
$\la\prod_i A_i$, and terms with one perpendicular factor vanish
by \eqref{eq:stat}. Each remaining choice of active parts $S$,
$|S|\ge2$, gives a row
\[
 \left(\prod_{i\notin S}A_i\right)
     \sum_e p(e)b_S(e)\prod_{i\in S} W_{x_i},
 \quad b_S(e)=
 \begin{cases}
     \omega_e a_{S^c}(e)-a_S(e),&S\ne[d],\\
     \omega_e,&S=[d].
 \end{cases}
\]
The subtraction has mean zero against the product of the $W$'s
by the proper marginal on $S$. For every proper active $S$ we have
\begin{equation}\label{eq:smallpair}
 \E_p |b_S|^2=2-2\Re\Lambda(u)=2\tau ,
\end{equation}
since both amplitude products have mean square one. Always
$|b_S|\le 2^{d+1}$. In the constant direction only full rows remain.

Let $j$ count active rows from $F^k$, with prefactor
$\binom kj\la^{k-j}$. At $u=\ind$ the factors $L_i$ are parallel.
Elsewhere the zero mean of $u_i$ gives
$L_i(\phi z)=n^{-1}\sum_{x\in X_i}\phi_x W_x$.
Regard each such factor as one free row of length one. Thus the
number $h$ of free rows is zero at the centre and $d(n-k)$ elsewhere.
Write $N=j+h$. In block $i$ there are $q_i$ active letters,
counting repetitions, and a remaining factor $A_i^{n-q_i}$.
A term survives the projection precisely when all $q_i\le l$, so
$N\le dl$. At $N=0$ the contribution is $\la^k Z(u)$.

\subsection{The reading in one block}
A choice of letters in each row gives a word. Tag every letter by
its part, and write $r_x$ for its multiplicity. On polynomials of
degree at most $n$ use the linear functional
$\mathcal M(V^q)=n^q/(n)_q$. The block pairing has value
\begin{equation}\label{eq:read}
 f_i=(-1)^{q_i}\mathcal M\left(
       \prod_{r_x=0} a_x\prod_{r_x>0}a_x^{r_x-1}(a_x^2-r_x V)
                           \right),
\end{equation}
with products over $X_i$. Indeed expand each $W_x$. Keeping $q$
unprojected letters $e_x$ gives zero if any of them coincide.
Otherwise the squarefree test gives $n^q/(n)_q$ times the product
of the omitted amplitudes. Of $r_x$ occurrences one may keep none,
or one in $r_x$ ways. This proves \eqref{eq:read} even at zero
amplitudes. The reading of the whole word is $\Phi\prod_i f_i$.

Suppose $N\ge1$, put $\beta^2=N/n$ and $D_x=|a_x^2-1|$. Call
a letter single when it occurs once in the whole word. We have
\begin{equation}\label{eq:singles}
   \left|\prod_i f_i\right|\le C_d^N\prod_{x\ \mathrm{single}}(\beta+D_x).
\end{equation}
For a proof put $m_r=\mathcal M((V-1)^r)$. Directly on monomials,
$n\mathcal M((V-1)P)=\mathcal M(V^2P')$ for $\deg P<n$. Thus
$m_0=1$, $m_1=0$ and
\[
 (n-r+1)m_r=(r-1)(m_{r-2}+2m_{r-1})\quad(2\le r\le n).
\]
For $r\le dN$ and sufficiently small $\alpha$, induction gives
$0\le m_r\le(8d\beta^2)^{\lceil r/2\rceil}$, using
$(r-1)/(n-r+1)\le2d\beta^2$ and $8d\beta^2\le1$.
Expand in $V-1$. The product of absent amplitudes is at most
$e^{q_i/2}$ by the mean square condition. Each nonsingle present
factor has absolute coefficient sum at most $8^{r_x}$.
Each single costs at most $D_x+\sqrt{8d}\beta$, as required.
At the centre, if there are $s_0$ singles in all, the same argument
gives the stronger bound $C_d^N\beta^{2\lceil s_0/2\rceil}$.
At fixed $N$, replacing all the functionals by evaluation at one
costs $O_{d,N}(1/n)$, since $m_1=0$.

\subsection{Exposing the rows}
Fix the active parts in all rows. Write $\mu_r$ for the absolute row
measure, given by $p(e)|b_S(e)|$ for a row from $F$, and uniform
measure in the prescribed part for a free row. We integrate over
the independent rows. For $H\ge1$ assume
\begin{equation}\label{eq:budget}
 H\beta\le1/(32d),\qquad H\sqrt{2\tau}\le1,\qquad
                   H\le N\ \text{if }d=3 .
\end{equation}
We claim that
\begin{equation}\label{eq:mixed}
 \int\prod_{x\ \mathrm{single}}(\beta+D_x)\prod_r d\mu_r
       \le C_d^N e^{dH\beta n\tau}\beta^{2j+h}H^{-j/6},
\end{equation}
where $C_d$ is independent of $H$.

Replace $D_x$ by $D'_x=D_x/(1+H\tau/\beta)$. This costs at most
$\exp(dNH\tau/\beta)=\exp(dH\beta n\tau)$ and ensures
$\sum_x D'_x\le8dn\beta/H$. Reveal the rows in any order.
Let $E_0$ be the active letters seen earlier, and put
\[
 W'_x=\beta+D'_x,\qquad
 P_x=1+H D'_x/\beta+\beta^{-2}\ind_{\{x\in E_0\}} .
\]
Then $\sum_xP_x\le10dn$ since $|E_0|\le dN$. We assign a positive
quantity $Q_r$ to a row with active letter set $A$. In a free row take
$Q_r=P_x$. For a row of length two take
$Q_r=\prod_{x\in A}P_x+H$. For $d\ge4$ and $|A|\ge3$, take the
product of the $P_x$ over $A$, dropping the first part if
$|A|=d$. Finally, for a full triple when $d=3$ take
\[
 Q_r=1+\sum_{x\in A}P_x+\sum_{\substack{x,y\in A\\x\ne y}}P_xP_y
       +H\beta^{-4}\ind_{\{\text{an earlier triple equals }A\}} .
\]
For every history $\int Q_r\,d\mu_r\le C_d$. For products this
uses the proper marginal and the bound on $b_S$. The extra $H$
on a pair costs at most one by \eqref{eq:smallpair}. The last
term on a triple costs at most $HN/(n^2\beta^4)=H/N\le1$,
since each specified triple has mass at most $1/n^2$.
Integrating backwards gives $\int\prod Q_r\le C_d^N$.

Now fix the word and randomize the order uniformly. We specify
exponents $p_r,b_r$ such that
\begin{equation}\label{eq:payment}
 \beta^{-p_r}H^{b_r}\prod_{\substack{x\in A\\x\ \mathrm{single}}}W'_x
       \le C_d Q_r,\qquad
 \E p_r\ge t_r,\qquad \E(p_r+b_r)\ge t_r+\frac{t_r-1}{6},
\end{equation}
where $t_r=1$ for free rows and $2$ otherwise. Call a letter old
if it has been seen earlier. Each nonsingle letter has probability
at least $1/2$ of being old.

For all rows except full triples in dimension three, count two
in $p_r$ per old letter and one per single among the letters retained
in the product defining $Q_r$. These costs are paid by $P_x$,
and a discarded single costs at most four. The expectation is at
least the number retained, which suffices with $b_r=0$ except for
pairs. For a pair take $b_r=1$ when neither letter is old and zero
otherwise. The extra factor is paid by
$H\prod(1+y_x)\le H+\prod(1+H y_x)$ on singles, with
$y_x=D'_x/\beta$. A letter occurring at least three times gives
a surplus $1/3$ in the expected exponent. Otherwise the pair meets
at most two other rows and precedes both with probability at least
$1/3$.

For a full triple in dimension three, write $a$ for the number of
old letters and $s_0$ for the number of singles in this row. Take
\[
 p_r=2\min(a,2)+\min(s_0,2-\min(a,2)).
\]
Give $b_r$ the value one for three singles or for a copy of an earlier
triple, and zero otherwise. The product terms in $Q_r$ pay for up
to two letters, and a copy uses the last term. For three singles
use $H W'_x W'_y\le5(2\beta+HD'_x+HD'_y)$, which follows by
expansion from $H\beta\le1$ and $D'_x,D'_y\le3$, and use
$W'_z\le\beta P_z$ for the third.

For $s_0=1$, $p_r\ge1+3a/2$ and $\E a\ge1$. For $s_0=2$,
$p_r=2+a$ and $\E a\ge1/2$. For $s_0=3$ we have $p_r=2$, $b_r=1$.
If $s_0=0$ then $p_r\ge4a/3$. When any letter occurs at least
three times, $\E a\ge5/3$. Otherwise each letter has one partner
row. With at least two distinct partners, $\Pr(a=3)\le1/3$, so
$\E p_r=2\E a-2\Pr(a=3)\ge3-2/3$. With just one partner the
two triples form an isolated identical pair. Then $\E p_r=2$
and $\E b_r=1/2$. This proves \eqref{eq:payment}.

Sum the exponents to get $p_*,b_*$. Jensen's inequality gives
\[
 \E[\beta^{-p_*}H^{b_*}]
 \ge(\beta H)^{-\E p_*} H^{\E(p_*+b_*)}
 \ge \beta^{-2j-h}H^{j/6}.
\]
The product over singles is independent of the order. Multiply
\eqref{eq:payment} over rows, average, then integrate and use the
bound on $\prod Q_r$ to prove \eqref{eq:mixed}.

\subsection{The geometric bound}
Call the summand indexed by $u$ in \eqref{eq:sectors} its sector.
Write $S_j(u)$ for the contribution at order $j$ in this sector.
There are at most $2^{dj}$ choices of the active parts. We have
$\binom kj\beta^{2j}\le N^j/j!\le e^N$.
At the centre $\la=1$. Elsewhere $j+n-k\le N\le d\alpha n$
and hence $k-j\ge3n/4$ if $\alpha$ is small enough.
Equations \eqref{eq:singles} and \eqref{eq:mixed} therefore give
\begin{equation}\label{eq:boundorder}
   |S_j(u)|\le C_d^{j+h}\beta^h H^{-j/6}e^{-n\tau/2}.
\end{equation}
The bound holds also with absolute values inside the word sum.

Choose $H_0$ with $C_d H_0^{-1/6}\le1/4$. Choose $\alpha$ small
enough that $H_0\sqrt{d\alpha}\le1/(32d)$, $C_d\sqrt{d\alpha}\le1/4$,
and all earlier upper bounds on $\alpha$ hold. We may further
decrease $\alpha$ for the central estimates below. Finally take
$\eps$ sufficiently small for localization and
$H_0\sqrt{2\eps}\le1$. Use $H=H_0$ for $N\ge H_0$ and $H=1$
otherwise. For $r=0,d,2d$ with $h\ge r$ this gives
\begin{equation}\label{eq:tail}
 |S_j(u)|\le C'_d\,2^{-j} e^{-n\tau/2}n^{-r/2}.
\end{equation}
Indeed, keep $r$ factors $\beta$ and absorb
$N^{r/2}4^{-j-h+r}$ into $O_d(2^{-j})$. The single case $N=0$
follows from its exact value. In particular for $k<n$, the total
over all noncentral members is $O_d(n^{1-d/2})$, and for $k\le n-2$
it is $O_d(n^{1-d})$.

At full size $k=n$, for $d\ge4$, the sector equals $W(u)+o(1)$
uniformly. By \eqref{eq:tail} we can first restrict to $j$ bounded
and $n\tau$ bounded, up to arbitrarily small error. For fixed $j>0$
the restrictions in \eqref{eq:budget} then allow any fixed $H$ for
all sufficiently large $n$. Sending $H$ to infinity in
\eqref{eq:boundorder} proves the assertion. This argument leaves
the family and the cutoff unchanged. Summing over at most $2n$
members in \eqref{eq:sectors} proves \eqref{eq:sum} for $d\ge4$.

%% file: cubic.tex
\section{The surviving triples}\label{sec:cubic}

\subsection{Full size in dimension three}
Take $k=n$, $d=3$. By \eqref{eq:tail} we first work at fixed $j$
and $n\tau\le K$ with $K$ fixed. Omit the copy term from $Q_r$ in
the triple case and give copies no bonus. The proof of
\eqref{eq:payment} now gives the same surplus on every active row
except members of isolated identical pairs of triples. An isolated
pair consists of two identical triples sharing no letter with any
other row. Even one row outside these pairs gives
$\E(p_*+b_*)\ge2j+1/6$. Since only the omitted term needed $H\le N$,
we may take $H=n^{1/4}$. Indeed $H\beta=\sqrt j\,n^{-1/4}$ and
$H\sqrt{2\tau}\le\sqrt{2K}\,n^{-1/4}$ both tend to zero.
The contribution of words with any such
outside row is $O_{j,K}(H^{-1/6})$. The restriction to these words
is legitimate because the order average is pointwise and the
positive majorant can be integrated without restriction.

It remains to consider $j=2r$ full triples in isolated pairs. Put
$\nu(e)=n^2p(e)^2$. This measure has mass $\kappa$ and is dominated
by $p$, since $n^2p(e)=\theta(e)\le1$. For a prescribed pairing,
equality in pairs gives measure $n^{-2r}\nu^{\otimes r}$ on the
representatives. The mass in $\nu^{\otimes r}$ with a letter
shared by two representatives is $O_r(1/n)$. Thus no division by
$\kappa$ is needed.

At $V=1$ the present factors of \eqref{eq:read} are
$a_x(a_x^2-2)=-a_x+O(D_x)$. There are $3r$ such letters and the
outer sign in the product of \eqref{eq:read} is positive. Including
$\Phi$, the reading is
\[
 (-1)^r Z(u)+O_r\left(1/n+\sum_{x\ \mathrm{present}}D_x\right).
\]
The product of absent amplitudes is bounded for fixed $r$. Under
the representative measure the sum of defects here integrates to
$O_r(\tau)$, since $\nu\le p$ and $\sum_{x\in X_i}D_x\le8n\tau$. To handle the row phases use
\[
 \E_p\Big|\prod_{x\in e}u_x-1\Big|^2
       \le(1+4\tau)^3-2\la+1=O(\tau),\qquad
 |\omega_e-1|\le2\Big|\prod_{x\in e}u_x-1\Big|.
\]
Dropping them costs $O_r(\sqrt\tau)$ in the representative integral.
Also $|\la^{n-j}-\la^n|\le j\tau$. There are $(2r)!/(2^r r!)$
pairings, so their total contribution is
\[
               \frac{(-\kappa/2)^r}{r!} W(u)+o_{r,K}(1).
\]
Summing by \eqref{eq:tail}, first truncating in $j$ and excluding
$n\tau>K$ at cost $O(e^{-K/2})$, proves that the sector equals
$e^{-\kappa/2}W(u)+o(1)$ uniformly. This finishes the proof of
\cref{prop:sum}.

\subsection{A uniform error at the centre}
For completeness we give a quantitative argument for the central
sector of dimension three, as used in the partial count~\cite{Vine}.
Here all active rows are full triples and $h=0$. Each order
$j\le\min(k,l)$ is unrestricted by the projection. We claim the
contribution of words outside isolated pairs is $O(1/n)$ after
summing over $j$.

Take $j\ge1$, $\beta^2=j/n$, and suppose a word has $u_0>0$ rows
outside isolated pairs and $s_0$ single letters. In a random order
write $a_r$ for the number of old letters in row $r$, put
$m_0=\sum_r\min(a_r,2)$, and let $g$ count copies of earlier
triples. The proof of \eqref{eq:payment} without the copy bonus,
counting all singles even when they were dropped there, gives
\[
 \E(2m_0+s_0)\ge 2j+u_0/6,\qquad
                      g\ge(j-u_0)/2 .
\]
For example, a row of three singles contributes three to $2m_0+s_0$
while it contributes only two to $p_r$ in \eqref{eq:payment}.
The integer $q=m_0+\lceil s_0/2\rceil-j$ is at most $3j$ and has
expectation at least $u_0/12$. Thus $q>u_0/24$ with probability
at least $1/(72j)$. Restore the copy term in $Q_r$. For every order
$\prod Q_r\ge\beta^{-2m_0}H^g$. On the indicated event,
$q\ge1$ and $\beta^{-1}\ge H$, so
\[
 \beta^{-2q}H^g\ge\beta^{-2}H^{j/24-1}.
\]
Indeed $2(q-1)\ge u_0/24-1$ using integrality when $u_0<24$.
Multiplying by the central reading bound
$C^j\beta^{2\lceil s_0/2\rceil}$, or equivalently using
$2m_0=2j+2q-2\lceil s_0/2\rceil$, we obtain
\[
 \beta^{2\lceil s_0/2\rceil}
 \le72j\,\beta^{2j+2}H^{1-j/24}\,\E_{\rm order}\prod Q_r .
\]
Integrate over the words as before and multiply by $\binom kj$.
The bound at this order is $C_1^j j^2 H^{1-j/24}/n$. Choose a
sufficiently large fixed $H$ with $C_1 H^{-1/24}<1/2$, decreasing
$\alpha$ if needed. Use $H=1$ for $j<H$. This proves the claim.

On a word consisting of $r$ isolated pairs the reading differs
from $(-1)^r$ by $O(C^{2r}/n)$ uniformly up to the cutoff. Indeed
the product in each block is $(1-2V)^r$, and all centred moments
of degrees two through $r$ are $O(1/n)$ there. To see the latter,
$m_2=1/(n-1)$ and the recurrence following \eqref{eq:singles}
keeps each subsequent moment below the maximum of the two preceding
ones for $r\le\alpha n$. The absolute coefficient sum in $V-1$ is
at most $3^r$. Dropping intersections between representatives costs
$O(r^2/n)$ in their measure. Including the number of pairings, the
main term at order $2r$ is therefore
\[
 \frac{(k)_{2r}}{n^{2r}}\frac{(-\kappa/2)^r}{r!},
\]
with summable errors $O(C_2^{2r}(1+r^2)/(n\,r!))$. Replacing
$(k)_{2r}/n^{2r}$ by $(k/n)^{2r}$ costs at most $\binom{2r}2/n$
by a union bound on collisions in $2r$ draws from $n$ letters,
requiring all draws to lie among the first $k$. This also covers
$2r>k$ with the falling factorial set to zero. The exponential
series beyond $2r>l$ costs $O(1/n)$. We obtain
$\exp(-\kappa k^2/(2n^2))+O(1/n)$ at the centre. Together with
\eqref{eq:tail} for $h\ge3$ and \eqref{eq:sectors}, this proves
the three-dimensional part of \cref{thm:partial}.

%% file: partials.tex
\section{Partial diagonals in higher dimensions}\label{sec:partials}

Let $d\ge4$. At the centre, only full rows occur and the projection
keeps precisely orders $j\le l$. We first bound the tail starting at
$j=4$. For $j>0$, $\beta^2=j/n$, the reading is at most
$C_d^j\beta^{s_0}$ for $s_0$ single letters. In each row ignore
the first part. For each of the $d-1$ remaining letters charge a
factor $1+\beta^{-2}\ind_{\{\mathrm{old}\}}$. The conditional mean
of the product in this row is at most $2^{d-1}$, since these
coordinates are independent uniform with at most $j$ old letters
in each part. Every nonsingle occurrence is old with probability
at least $1/2$ over orders. Jensen's inequality, as in
Appendix~\ref{sec:words}, bounds the mean of the product of all charges
from below by $\beta^{-(d-1)j+s_0}$. Integrate in reverse order.
Including $\binom kj\le(e/\beta^2)^j$ yields
\[
 |S_j(\ind)|\le C_d^j(j/n)^{(d-3)j/2}.
\]
Extract $(j/n)^{2(d-3)}$ for $j\ge4$. For $\alpha$ small enough
the remaining factors are bounded by a constant times $2^{-j}$,
and the tail is $O_d(n^{6-2d})=O_d(n^{2-d})$.

For the first three orders write $B=\theta-1/n$. Replacing $\theta$
by $1/n+tB$ multiplies the full active row by $t$ and leaves
the axial term unchanged, since all proper marginals are uniform.
Thus for $j\le\min(k,l)$, extracting $t^j$ in \eqref{eq:coef} gives
\[
 S_j(\ind)=\frac{(k)_j n^j}{(n)_j^d}P_j(B).
\]
Indeed, after the $j$ entries with weight $B$ have been chosen,
there are $(n-j)_{k-j}^d/(k-j)!$ choices for the remaining entries,
each of weight $1/n$. The first order is zero, and the next two
identities are due to Taranenko~\cite[Propositions~1 and~2]{order3},
\[
 P_2(B)=\frac{(-1)^d}{2}\sum_e B(e)^2,\qquad
 P_3(B)=\frac{2^{d-1}}3\sum_e B(e)^3 .
\]
For a direct verification expand the distinctness conditions on
ordered rows in each part. Any partition with a singleton gives
zero by the line sum of $B$. The single block has coefficient $-1$
at two rows and $2$ at three rows, and we divide by $j!$.

We have $\sum B^2=n^{d-1}(\kappa-1/n)$ and $\sum|B|^3\le\sum B^2$.
Hence the third order costs $O_d(n^{5-2d})$, and the second is
\[
 \frac{(-1)^d\kappa k(k-1)}{2n^{d-1}}+O_d(n^{2-d}).
\]
Orders exceeding $k$ are read as zero. Adding the zeroth order one,
the residual in \eqref{eq:sectors} and the noncentral bounds from
\eqref{eq:tail} proves the corrected formula for $k\le n-2$.
For $k<n$ the second order is $O_d(n^{3-d})=O_d(n^{1-d/2})$.
This completes the proof of \cref{thm:partial}.

%% file: lean-status.tex
\section*{Formal verification}

The accompanying Lean 4.36.0 development, with Mathlib 4.36.0, proves
\cref{thm:gap,thm:stable,thm:max,thm:partial} and the positive diagonal
assertion of \cref{cor:near}. In \texttt{ArrayPermanents} the two
ratios to the integral optimum are \texttt{integrality\_gap} and
\texttt{explicit\_gap}. The latter compares every indicated array with
an attained positive integral maximum. In \texttt{stability\_three}
the two implications are uniform in the array, with both distances
measured using the same maps. The limits, construction at exceptional orders and exact
reduction are \texttt{maximum\_limit}, \texttt{half\_construction}
and \texttt{integral\_maximum}. For partial counts we prove \texttt{partial\_three}
in dimension three and both \texttt{partial\_higher} and
\texttt{partial\_correction} in higher dimensions. Diagonals are unordered sets, and
\texttt{near\_diagonal} requires each of their entries to be positive.

The proof includes the full-size stationary sum and the weighted
two-entry bound of \cref{lem:two}. In the \texttt{NearTransversals} library the weighted estimate
from \cite{Vine} is called \texttt{weighted\_all\_sizes}. Its relative error
gives the additive error for $U_k$ since the exponential is at most one.
The formal comparison of maxima invokes the Latin optimum theorem
from \cite{Latin}, also included. The higher-dimensional proof
uses the localization method of \cite{Steiner}. At the centre in higher dimensions,
parity bounds suffice for the third order. The formal proof of
\cref{lem:bijective} uses marks in three fixed directions and a
cutoff chosen in terms of the tolerance. It needs only an upper
bound of $1/2$ in the missing-label argument. The stationary family
is existential and the two-entry estimate retains both weights. The interpretation in terms
of Latin hypercubes and the expansion in \cref{cor:emm} using
\cite{EMM} are outside the formal claims.

%% file: disclosure.tex
\newpage
\section*{Use of artificial intelligence}
The author directed the project and selected the questions and results.
Astra 6.3, used through Codex, developed the original arguments for the
fractional maximum. Earlier work on the Latin square case used Astra 6.3 and
Neon. Astra 6.3 also developed the final proofs, wrote the Lean
formalization and the manuscript, and checked references. Separate sessions
of the same model were used for mathematical review and for the audit of the
formal statements. Claude Opus 5.6 (Anthropic) was used for a further
literature search, a last check of the formal statements and small edits of
the text.
No human expert has reviewed the proofs.